\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\newcommand{\Gb}{\overline G}
\newcommand{\Gm}{\underline\Gamma}

\title{How Long Can One Opinion Dominate\\ in the Asynchronous DeGroot Dynamics?}
\hypersetup{pdftitle={How Long Can One Opinion Dominate in the Asynchronous DeGroot Dynamics?},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the asynchronous DeGroot dynamics every vertex of a graph replaces its opinion, at rate $1$, by the average of the opinions of its neighbours. The opinion of a vertex at time $t$ is a weighted average of the initial opinions. On infinite graphs of bounded degree the weights spread out. We study the probability $p_t(\eps)$ that one of the weights is still at least $\eps$ at time $t$. A known upper bound is $\exp(-t^\beta)$ with a small universal $\beta>0$, and it was conjectured that $p_t(\eps)\le e^{-ct}$ with some $c=c(\eps)>0$.
\begin{itemize}[leftmargin=1.5em]
\item There is an infinite connected graph with all degrees at most $4$ such that, for every start and every $\eps\in(0,1)$, $p_t(\eps)\ge\frac38\exp(-456\sqrt t/(1-\eps)^2)$ at arbitrarily large times $t$. So the conjectured bound does not hold on this graph.
\item For simple random walk on every infinite connected graph of bounded degree, and more generally for reversible chains with stationary weights of bounded ratio and return probabilities of order $1/\sqrt k$, $p_t(\eps)\le\exp(-c\,\eps^2\sqrt t)$ for large $t$. So $\frac12$ is the best exponent of $t$ in this class.
\item The conjectured rate holds on the grids $\Z^d$ of every dimension, and on all graphs of bounded degree for which the expected number of returns of the walk is uniformly bounded.
\end{itemize}
\end{abstract}

\section{Introduction}

Let $P$ be the transition matrix of an irreducible Markov chain on a countable set $V$, for example of the simple random walk on a connected graph. Every $v\in V$ has an independent Poisson clock of rate $1$. In the \emph{asynchronous DeGroot dynamics}~\cite{E1} every vertex holds an opinion, and when the clock of $v$ rings, its opinion $f(v)$ is replaced by $\sum_uP_{vu}f(u)$.

The opinion of a vertex $o$ at time $t$ is a weighted average of the initial opinions. Reading the clocks backwards, its weights form a \emph{fragmentation process}: $m_0(o,\cdot)=\one_o$, and when the clock of $v$ rings, the weight at $v$ is moved to the vertices $u$ in the proportions $P_{vu}$. We write $m_t(o,v)$ for the weight at $v$ at time $t$ and
\[
A_t=A_t(\eps)=\{m_t(o,v)\ge\eps\text{ for some }v\in V\}.
\]
Equivalently, let $X$ be a walk that starts in $o$ and makes a step from its present vertex whenever the clock of that vertex rings, with independent choices of the directions. Then $m_t(o,v)=\Pb(X_t=v\mid\text{clocks})$, and $X$ is a continuous-time walk with jump rate $1$.

Throughout $V$ is infinite. In~\cite{E1} it is assumed that
\begin{equation}\label{ass}
\sup_{u,v}P^k(u,v)\le\frac{C_0}{\sqrt k}\qquad\text{for all }k\ge1 .
\end{equation}
This holds for the simple random walk on an infinite connected graph of bounded degree, with $C_0$ depending only on the maximal degree. In~\cite{E1} it is shown that under~\eqref{ass} $\Pb(A_t)\le\exp(-t^\beta)$ for large $t$, with a small universal $\beta>0$. Conjecture~3.4 of~\cite{E1} states that the probability is at most $e^{-ct}$ with some $c=c(\eps)>0$; we read it for large $t$ and under the same assumption. Since $o$ does not ring up to time $t$ with probability $e^{-t}$, no better rate is possible.

\begin{theorem}\label{A}
There is an infinite connected graph with all degrees at most $4$ such that for its simple random walk, every start $o$ and every $\eps\in(0,1)$ there are times $t_k\to\infty$ with
\[
\Pb(A_{t_k}(\eps))\ge\frac38\exp\Bigl(-\frac{456\sqrt{t_k}}{(1-\eps)^2}\Bigr).
\]
\end{theorem}

So on this graph $\Pb(A_t)\le e^{-ct}$ does not hold for all large $t$, for any $c>0$, even if $c$ may depend on $o$ and $\eps$.

We call the chain \emph{reversible with ratio $D$} if $\pi_uP_{uv}=\pi_vP_{vu}$ for weights with $1\le\pi_u\le D$. For the simple random walk on a graph with degrees at most $D$ one takes the degrees. Put
\[
G_\lambda=(\lambda+I-P)^{-1}=\sum_{k\ge0}\frac{P^k}{(1+\lambda)^{k+1}},\qquad\Gb(t)=\sup_vG_{1/t}(v,v).
\]

\begin{theorem}\label{B}
Let the chain be reversible with ratio $D$ on an infinite set $V$. For all $o$, all $\eps\in(0,1]$ and all $t\ge1$
\[
\Pb(A_t)\le\frac1\eps\Bigl[(3t+1)\Bigl(2\exp\Bigl(-\frac{\eps^2t}{300\,D\,\Gb(t)}\Bigr)+e^{-t/3}\Bigr)+e^{-1.29t}\Bigr].
\]
\begin{enumerate}[(a)]
\item Under~\eqref{ass}, $\Pb(A_t)\le\exp(-c\,\eps^2\sqrt t)$ for all $t\ge t_0(C_0,D,\eps)$, with $c=c(C_0,D)>0$.
\item If $\Gb(t)\le G$ for all $t$, then $\Pb(A_t)\le\exp(-c\,\eps^2t/(DG))$ for all $t\ge t_0(D,G,\eps)$, with an absolute constant $c>0$. This covers $\Z^d$ for $d\ge3$.
\end{enumerate}
\end{theorem}

By Theorems~\ref{A} and~\ref{B}(a) the exponent $\frac12$ of $t$ is the best one for the class of reversible chains in the setting of~\cite{E1}. Recurrent graphs can still have the conjectured rate. Let $\Gamma_n(v)=\sum_{k\le n}P^k(v,v)$ and $\Gm_n=\inf_v\Gamma_n(v)$.

\begin{theorem}\label{C}
Let the chain be reversible with ratio $D$, let~\eqref{ass} hold, and suppose that for every $\delta>0$ there are $\eta\in(0,1)$ and $t_1$ with
\begin{equation}\label{Rc}
\eta\,\Gb(t)\le\delta\,\Gm_{\lceil6\eta t\rceil}\qquad\text{for all }t\ge t_1 .
\end{equation}
Then for every $\eps\in(0,1]$ there are $c>0$ and $t_0$ with $\Pb(A_t)\le e^{-ct}$ for all $t\ge t_0$ and all $o$. This covers $\Z$, where $c$ can be taken of order $\eps^4$, and $\Z^2$, where $c$ can be taken of order $\eps^2$.
\end{theorem}

\paragraph{Ideas.} For Theorem~\ref{A} a binary tree with $n$ vertices is attached to a long line. The weight in the tree stays there for a time of order $n^2$, since the line is thin, while any weight in the tree reaches the root within a time of order $n$. If the root does not ring for a time of order $n$, almost all of the weight collects in the root. This has probability $e^{-Cn}$, and at a time $t$ of order $n^2$ this is $e^{-C'\sqrt t}$. Larger and larger trees along one line give a single graph.

For the upper bounds, the weight $m_t(o,v)$ for fixed $v$ is read as the opinion of $o$ in the dynamics that starts with opinion $1$ at $v$ and $0$ elsewhere. Its energy, the sum of the squared differences over the edges, decreases at each ring. Its sum of squares $N$ may grow, but it passes a level $K$ with probability at most $2e^{-cK}$, and while $N\le K$ the energy falls to order $K/t$ with high probability. A large opinion then needs $K$ of order $\sqrt t$ in general, and of order $t$ if the returns of the walk are bounded. In the line and in the plane a second step shows that $N$, once small, remains so. The vertex with the large weight can be any of a very large number of vertices; this costs only a factor of order $t$, since the sequence of vertices that the walk visits is independent of the clocks.

\paragraph{Related work and scope.} The model, the fragmentation process, the bound $\exp(-t^\beta)$ and the conjecture are from~\cite{E1}; this bound also covers chains that are not reversible, for which the best exponent is open. For the variant in which the two ends of an edge average, the corresponding probability is exponentially small on every infinite graph of bounded degree; this follows from Lemma~2.2 of~\cite{E2}. So the two processes differ in this respect. The graph of Theorem~\ref{A} is built for this purpose, and the lower bound holds at a sequence of times. It is open which graphs have the rate $e^{-ct}$, and what the right power of $\eps$ is. The constants $456$ and $\frac38$ are not optimized. To our knowledge the three theorems are new.

\section{A graph with slow decay: proof of Theorem~\ref{A}}

\paragraph{The graph.} Take the half-line $0,1,2,\dots$ with positions $x_1=1<x_2<\dots$. At $x_k$ attach a perfect binary tree $T_k$ of depth $d_k$ with root $r_k=x_k$ and $n_k=2^{d_k+1}-1$ vertices, and let $x_{k+1}=x_k+n_k$. Let $S_k$ be the number of edges to the left of $r_k$, including those of the earlier trees. Choose $d_k\ge1$ so large that $n_k\ge kS_k$. All degrees are at most $4$, and $r_k$ has degree $4$.

Fix $o$ and $\eps$ and put $a=1-\eps$ and $\kappa=(a/40)^2$. Let $k$ be so large that $o$ lies to the left of $r_k$, and write $r,T,n,S$ for $r_k,T_k,n_k,S_k$. Let $\tau=\kappa n^2$. In the following $o(1)$ refers to $k\to\infty$.

\paragraph{Step 1: walks in the tree reach the root fast.} The mean time from the root of a subtree with $m$ vertices to its parent is $2m-1$. So from every vertex of $T$ the mean time to hit $r$ is at most $\sum_{j\le d_k}(2(2^j-1)-1)\le2n$. By Markov's inequality, used $j$ times, the time to hit $r$ exceeds $4nj$ with probability at most $2^{-j}$.

\paragraph{Step 2: visits to the root.} Start the walk in $r$. Let $L_1,L_2,\dots$ be the lengths of the cycles between successive returns to $r$, and let $J$ be the number of cycles that begin before time $\tau$. Then $\sum_{i\le J}\min(L_i,\tau)\le2\tau$, so $\E J\le2\tau/\E\min(L_1,\tau)$ by Wald's identity. A cycle enters $T$ with probability $\frac12$, and then its mean time in $T$ is $n-2$. By Step~1 the part beyond $\tau$ has mean $o(1)$, since $\tau/(4n)=\kappa n/4\to\infty$. So $\E\min(L_1,\tau)\ge n/5$ and $\E J\le10\tau/n$.

\paragraph{Step 3: time outside the tree.} A cycle goes to the left with probability $\frac14$, and then its mean time outside $T$ is at most $2S$. It goes to the right with probability $\frac14$. Put $l=\lceil\sqrt\tau\rceil\le n$, so that no other tree is met within distance $l$. The mean time until the walk returns to $r$ or reaches distance $l$ is at most $l$, it reaches distance $l$ with probability $1/l$, and after that at most $\tau$ more is counted. So the time outside $T$ in a cycle that goes to the right, truncated at $\tau$, has mean at most $2\sqrt\tau+1$. By Wald's identity the average of $\Pb_r(X_s\notin T)$ over $s\in[0,\tau]$ is at most
\[
\frac{10}n\cdot\frac{2\sqrt\tau+1+2S}4=5\sqrt\kappa+\frac{5S}n+O\Bigl(\frac1n\Bigr)=\frac a8+o(1).
\]

\paragraph{Step 4: from $o$.} The mean time from $o$ to $r$ is at most $2S^2$. This adds at most $2S^2/\tau=O(1/k^2)$ to the average. So there is a time $s\in[\tau/2,\tau]$ with $\Pb_o(X_s\notin T)\le a/4+o(1)$.

\paragraph{Step 5: the root is silent.} Let $h=8n/a$ and $t=s+h$, and let $H$ be the event that $r$ does not ring in $(s,t]$. Then $\Pb(H)=e^{-h}$, and $H$ is independent of the other clocks and of the clock of $r$ up to time $s$. Given $H$, a walk that is in $T$ at time $s$ moves as usual until it hits $r$, and then it stays there. By Step~1 it has not reached $r$ by time $t$ with probability at most $2n/h=a/4$. So
\[
\E[m_t(o,r)\mid H]=\Pb(X_t=r\mid H)\ge1-\frac a2-o(1)\ge1-\frac{5a}8
\]
for large $k$. Since $m_t\le1$,
\[
\Pb(m_t(o,r)\ge\eps\mid H)\ge\frac{1-\frac58a-\eps}{1-\eps}=\frac38 .
\]

\paragraph{Step 6: the exponent.} From $t\ge\tau/2=a^2n^2/3200$ we get $n\le57\sqrt t/a$ and $h\le456\sqrt t/a^2$. So $\Pb(A_t)\ge\frac38e^{-h}\ge\frac38\exp(-456\sqrt t/a^2)$, and $t\to\infty$ as $k\to\infty$.\qed

\section{Tools for the upper bounds}

\begin{lemma}\label{union}
For every $P$ and $t>0$,
\[
\Pb(A_t)\le\frac1\eps\Bigl[(3t+1)\sup_v\Pb(m_t(o,v)\ge\eps)+e^{-1.29t}\Bigr].
\]
\end{lemma}
\begin{proof}
Since $m_t(o,v)=\Pb(X_t=v\mid\text{clocks})$,
\[
\Pb(A_t)\le\frac1\eps\,\E\sum_vm_t(o,v)\one\{m_t(o,v)\ge\eps\}=\frac1\eps\,\Pb(m_t(o,X_t)\ge\eps).
\]
Write $X_t=Y_M$, where $Y$ is the sequence of the visited vertices and $M$ is the number of steps, which is a Poisson variable with mean $t$. The $n$-th step uses the $n$-th direction variable, so $Y$ is independent of the clocks, and $m_t$ is a function of the clocks. If $M\le3t$, then $X_t$ is one of $Y_0,\dots,Y_{\lfloor3t\rfloor}$. Condition on $Y$ and sum over these at most $3t+1$ vertices. Moreover $\Pb(M>3t)\le e^{-t(3\ln3-2)}\le e^{-1.29t}$.
\end{proof}

\paragraph{Duality.} For fixed $t$ and $v$ the function $u\mapsto m_t(u,v)$ has the law of $f_t$, where $f$ is the DeGroot dynamics from $f_0=\one_v$; this is the reversal of the clocks in time. From now on the chain is reversible with ratio $D$. Put $\mathcal L=I-P$. A ring at $u$ replaces $f(u)$ by $f(u)-l_u$ with $l=\mathcal Lf$, and $0\le f\le1$.

For a finite set $V'$ that contains $v$, let only the vertices of $V'$ ring, and keep $f=0$ outside. This $f^{V'}$ increases to $f$ as $V'$ grows, so bounds that are uniform in $V'$ pass to the limit. Below, $f=f^{V'}$, and sums over rings are over $V'$. Put
\[
N=\sum_u\pi_uf(u)^2,\qquad E=\ip f{\mathcal Lf}_\pi=\sum_{u\in V'}\pi_uf(u)l_u,\qquad|l|^2=\sum_{u\in V'}\pi_ul_u^2 .
\]
A ring at $u$ changes $N$ by $\pi_u(-2f(u)l_u+l_u^2)$ and $E$ by $-(1+P_{uu})\pi_ul_u^2$. So $E$ does not increase. At time $0$ both $N$ and $E$ are at most $D$. By the Cauchy-Schwarz inequality $E^2\le N|l|^2$.

\begin{lemma}\label{N}
$\Pb(\sup_sN_s\ge K)\le2e^{-K/(50D)}$ for every $K>0$.
\end{lemma}
\begin{proof}
Let $a=1/(50D)$ and $W=\exp(aN+2aE)$. At a ring at $u$ the exponent changes by at most $x_u=-2a\pi fl+(a-2a)\pi l^2$ with all functions taken at $u$, and the change is at least $-7aD\ge-1$ and at most $7aD$. We use $e^x-1\le x+x^2$ for $x\le1$. The sum of the changes is at most $-2aE-a|l|^2$, and the sum of their squares is at most $2D(9a^2+16a^2)|l|^2=a|l|^2$, because the change of $N$ is at most $3\pi|l|$ and that of $E$ at most $2\pi|l|$ in absolute value. As $E\ge0$, $W$ is a supermartingale with $W_0\le e^{3aD}<2$, and $W\ge e^{aN}$.
\end{proof}

\begin{lemma}\label{En}
$\Pb(N\le K\text{ on }[0,t],\ E_t\ge4K/t)\le e^{-t/3}$ for all $K,t>0$.
\end{lemma}
\begin{proof}
Let $F=\exp(-K/E)\le1$, with $F=0$ if $E=0$. Since $1/E'-1/E\ge(E-E')/E^2$, a ring at $u$ multiplies $F$ by at most $\exp(-z_u)$ with $z_u=K\pi_ul_u^2/E^2$. While $N\le K$ we have $\sum_uz_u\ge K/N\ge1$, so the drift is at most $-F\sum_u(1-e^{-z_u})\le-(1-1/e)F$. Hence $\E[F_t;N\le K\text{ on }[0,t]]\le e^{-0.63t}$, and $F_t\ge e^{-t/4}$ on the event.
\end{proof}

\begin{lemma}\label{pt}
For $f=f^{V'}$ as above, $f(u)^2\le\Gb(t)(E+N/t)$ for all $u$ and $t>0$. Under~\eqref{ass}, $\Gb(t)\le(1+2.13\,C_0)\sqrt t$ for $t\ge1$.
\end{lemma}
\begin{proof}
The first bound is the Cauchy-Schwarz inequality for the form $\ip{\cdot}{(\mathcal L+1/t)\,\cdot}_\pi$, applied to $f$ and $G_{1/t}\one_u/\pi_u$, with $\pi_u\ge1$. For the second,
\[
\Gb(t)\le1+C_0\sum_{k\ge1}\frac{(1+1/t)^{-k}}{\sqrt k}\le1+C_0\sqrt{\frac\pi{\ln(1+1/t)}},
\]
where $\pi$ is the number $3.14\ldots$, and $\ln(1+1/t)\ge\ln(2)/t$ for $t\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
Let $K=\eps^2t/(6\Gb(t))$. Outside an event of probability at most $2e^{-K/(50D)}+e^{-t/3}$ we have $N\le K$ on $[0,t]$ and $E_t<4K/t$, by Lemmas~\ref{N} and~\ref{En}. Then Lemma~\ref{pt} gives $f_t(u)^2\le5K\Gb(t)/t=\frac56\eps^2$ for all $u$. This is uniform in $V'$, so in the limit it bounds $\Pb(m_t(o,v)\ge\eps)$ for every $v$. Lemma~\ref{union} gives the inequality. Part~(a) follows with Lemma~\ref{pt}, and (b) is immediate. On $\Z^d$ with $d\ge3$ the expected number of returns is finite, so $\Gb$ is bounded.
\end{proof}

\section{Graphs with the conjectured rate: proof of Theorem~\ref{C}}

\begin{lemma}\label{stay}
Let $s_0\ge80$ and $K\ge58D$. If $N_{s_0}\le K/4$ and $E_{s_0}\le K/s_0$, then the conditional probability that $N$ exceeds $K$ after time $s_0$ is at most $e^{-s_0/224}$.
\end{lemma}
\begin{proof}
Let $\vartheta=28K\ge1600D$, $a=s_0/(112K)$, $b=\vartheta a^2$ and $W=\exp(aN+bE)$. Then $a/b=4/s_0\le\frac1{20}$. Put $\rho_u^2=b\pi_ul_u^2$. At a ring at $u$ the exponent changes by
\[
x_u=-2a\pi fl-\bigl(b(1+P_{uu})-a\bigr)\pi l^2,\qquad|2a\pi fl|\le2\rho_u\sqrt{D/\vartheta}\le\frac{\rho_u}{20} .
\]
Call $u$ \emph{big} if $\rho_u\ge\frac14$. Then $x_u\le\rho_u/20-0.95\rho_u^2\le-0.0468$ and $e^{x_u}-1\le-0.0457$. If $u$ is not big, put $q=1+P_{uu}\in[1,2]$. Then $|x_u|\le\rho_u(\frac1{20}+\frac q4)<1$ and
\[
e^{x_u}-1\le x_u+x_u^2\le-2a\pi fl-\Bigl(q-\tfrac1{20}-\bigl(\tfrac1{20}+\tfrac q4\bigr)^2\Bigr)\rho_u^2\le-2a\pi fl-0.8\rho_u^2 .
\]
If no vertex is big, the sum over $u$ is at most $-2aE\le0$. Otherwise let $y^2$ be the sum of $\pi_ul_u^2$ over the vertices that are not big. Their contribution is at most
\[
2a\sqrt N\,y-0.8\,b\,y^2\le\frac{a^2N}{0.8\,b}\le\frac{1.25K}\vartheta<0.0447
\]
while $N\le K$, and a big vertex contributes at most $-0.0457$. So $W$ is a supermartingale until $N$ exceeds $K$, and then $W\ge e^{aK}$. At time $s_0$ the exponent is at most $aK/4+28K\,a^2K/s_0=aK/2$. So the probability is at most $e^{-aK/2}=e^{-s_0/224}$.
\end{proof}

\begin{lemma}\label{hold}
Let $n=\lceil6s_0\rceil$. Outside an event of probability at most $De^{-2.1s_0}$,
\[
N_s\le\frac{(2n+1)D}{\Gamma_n(v)}+1\qquad\text{for all }s\le s_0 .
\]
\end{lemma}
\begin{proof}
Let $h_n(u)=\Pb_u(Y\text{ hits }v\text{ within }n\text{ steps})$. Since $Y$ is independent of the clocks,
\[
f_s(u)\le h_n(u)+\Pb_u(X_s=v\text{ after more than }n\text{ steps}\mid\text{clocks}).
\]
The last term is at most $2^{-n}R_s(u)$, where $R_0=\one_v$ and a ring at $u$ adds $2PR(u)$ to $R(u)$; this $R_s(u)$ dominates the conditional expectation of $2^{\#\text{steps}}\one\{X_s=v\}$. $R$ does not decrease in $s$, and $\E\sum_u\pi_uR_{s_0}(u)\le\pi_ve^{2s_0}$. By Markov's inequality $\sum_u\pi_uR_{s_0}(u)\le2^n$ outside an event of probability at most $D2^{-n}e^{2s_0}\le De^{-2.1s_0}$. Then $N_s\le\sum_u\pi_uf_s(u)\le\sum_u\pi_uh_n(u)+1$ for all $s\le s_0$. Finally $h_n(u)\Gamma_n(v)\le\sum_{k\le2n}P^k(u,v)$ and $\sum_u\pi_uP^k(u,v)=\pi_v\le D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]
Let $K=\eps^2t/(6\Gb(t))$ and $s_0=\eta t$. Use~\eqref{Rc} with $\delta=c_1\eps^2/D$ for a small absolute constant $c_1$. By Lemma~\ref{pt}, $K$ is at least of order $\eps^2\sqrt t/(1+C_0)$, so it tends to infinity. Hence for $t\ge t_0$ we have $s_0\ge80$ and $K\ge58D$, and the bound of Lemma~\ref{hold} is at most $K/4$. We use in turn:
\begin{itemize}
\item Lemma~\ref{hold}: $N\le K/4$ on $[0,s_0]$, outside probability $De^{-2.1s_0}$;
\item Lemma~\ref{En} with $K/4$ and $s_0$: $E_{s_0}\le K/s_0$, outside probability $e^{-s_0/3}$;
\item Lemma~\ref{stay}: $N\le K$ on $[s_0,t]$, outside probability $e^{-s_0/224}$;
\item Lemma~\ref{En} with $K$ and $t$: $E_t\le4K/t$, outside probability $e^{-t/3}$.
\end{itemize}
Then $f_t(u)^2\le5K\Gb(t)/t<\eps^2$ for all $u$ by Lemma~\ref{pt}. With Lemma~\ref{union}, $\Pb(A_t)\le e^{-\eta t/300}$ for large $t$.

On $\Z$ we have $\Gb(t)\le C\sqrt t$ and $\Gm_n\ge c\sqrt n$, so~\eqref{Rc} holds with $\eta$ of order $\delta^2$, that is of order $\eps^4$. On $\Z^2$ we have $\Gb(t)\le C\log t$ and $\Gm_n\ge c\log n$ for large $t$ and $n$, so $\eta$ can be of order $\delta$, that is of order $\eps^2$.
\end{proof}

Theorem~\ref{C} does not apply to the graph of Theorem~\ref{A}. At the root of a tree with $m$ vertices, $\Gamma_n$ is of order $n/m$ for $m\le n\le m^2$. So a time that is shorter by a factor $\eta$ also lowers $\Gamma$ by this factor, and~\eqref{Rc} fails.

\section{Numerical checks}

Scripts are in the folder \texttt{laif/degroot-weight-tail/sim} of \url{https://github.com/ssenge/LAIF}. They check the identities and drift inequalities of Sections~3 and~4 on random finite graphs, and the collection of the weight in the root of a single tree with up to $511$ vertices. Theorem~\ref{C} is not simulated as a whole.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}